\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{tikzpagenodes}
\usepackage{graphicx}
\usepackage{pdflscape}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={On the Motion of Numbers},pdfauthor={F. D. W. H. K.},pdflang={en}}

\newcounter{changemark}

\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}

\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{On the Motion of Numbers}
\author{F.\,D.\,W.\,H.\,K.\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{2 April 2026}

\newtheorem{definition}{Definition}
\newtheorem{proposition}{Proposition}
\newtheorem{remark}{Remark}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem*{EDMTsupplementremark}{Remark}
\newcommand{\SupplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (suppstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- suppstart) {\_};%
  }%
}
\newcommand{\SupplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (suppend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- suppend) {\_};%
  }%
}

\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 2 avril 2026. DOI de version : 10.5281/zenodo.19390887.\\
  \textit{Version canonique :} 16 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22780091.\\
  31 octobre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}
\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-16.15mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
For a natural number \(x\), we observe motion in its appearances across growing
multiplication tables. For each \(n\ge1\), the number \(x\) either fails to
occur in the \(n\times n\) multiplication table, or occurs through one or more
ordered factor pairs \((a,b)\) with \(ab=x\) and \(1\le a,b\le n\). This yields
the first table in which \(x\) appears, the growing family of its admissible
ordered factor pairs, and the Euclidean coordinates of \(x\) under division by
\(n\),
\[
x=\lfloor x/n\rfloor n+(x\bmod n).
\]
These objects fit together into a number-first counterpart to Euclidean
decomposition. In this sense, the motion described here may be read as
Euclidean composition of the number across growing bases. We record elementary
definitions, the first appearance of the number, the filtration of admissible
ordered factorizations, the occupancy schedule of its Euclidean cell, and the
Euclidean motion of that cell.
\end{abstract}

Throughout this note, natural numbers are positive.

\section{Introduction}

Euclidean decomposition organises multiplication tables by quotient and
remainder. For a fixed \(n\), each product in the \(n\times n\) multiplication
table may be written as
\[
a\cdot b=q\cdot n+r,
\qquad
1\le a,b\le n,
\qquad
0\le r<n.
\]
This yields a joint quotient--remainder distribution and, by forgetting
multiplicity, a support that records which numbers appear in the table.

Here we proceed in the reverse direction. Instead of beginning with all
products at a fixed level \(n\), we fix a single natural number \(x\) and ask
how it appears as the table size grows. At first it may be absent. Then, at a
first level \(n_0(x)\), it appears. After that, more and more ordered factor
pairs may enter.

At every level \(n\), the same integer \(x\) has the unique Euclidean
coordinate
\[
\bigl(\lfloor x/n\rfloor,\ x\bmod n\bigr).
\]
Before the first appearance of \(x\), this coordinate exists but is not
occupied by a product equal to \(x\). From \(n_0(x)\) onward, the coordinate is
occupied, and its internal multiplicity grows as further ordered factor pairs
become admissible.

\medskip
\noindent
We recognise in this a natural motion of the number across Euclidean frames.

\clearpage
\section{Elementary definitions}

\begin{definition}
For each \(n\ge1\), define the ordered factor family of \(x\) at level \(n\) by
\[
P_x(n)
=
\{(a,b):1\le a,b\le n,\ ab=x\}.
\]
\end{definition}

\noindent
Thus \(P_x(n)\) records those ordered pairs visible in the \(n\times n\)
multiplication table whose product is \(x\).

\begin{definition}
Define the Euclidean coordinate of \(x\) at level \(n\) by
\[
x=q_n n+r_n,
\qquad
q_n:=\lfloor x/n\rfloor,
\qquad
r_n:=x\bmod n,
\qquad
\text{with }0\le r_n<n.
\]
\end{definition}

\noindent
This gives a unique pair \((q_n,r_n)\) for every \(n\ge1\).

\begin{definition}
The Euclidean trajectory of \(x\) is the sequence
\[
n\longmapsto(q_n,r_n)
=
\bigl(\lfloor x/n\rfloor,\ x\bmod n\bigr).
\]
\end{definition}

\begin{definition}
The support schedule of \(x\) is
\[
N(x)
:=
\{n\ge1:P_x(n)\neq\varnothing\}.
\]
\end{definition}

\noindent
Thus \(N(x)\) records the levels at which the Euclidean coordinate of \(x\)
is occupied by at least one product equal to \(x\).

\section{First appearance}
\noindent\textit{Actual.}

The first structural question is: when does the number appear?

\begin{definition}
The first appearance of \(x\) is
\[
n_0(x)
:=
\min\{n\ge1:P_x(n)\neq\varnothing\}.
\]
\end{definition}

\noindent
Equivalently, \(n_0(x)\) is the first table size in which \(x\) appears.

\begin{proposition}
For every \(x\ge1\),
\[
n_0(x)
=
\min_{d\mid x}\max(d,x/d).
\]
\end{proposition}

\begin{proof}
The condition
\[
P_x(n)\neq\varnothing
\]
means that there exists a factor pair
\[
x=ab
\]
with \(1\le a,b\le n\). For a given divisor \(d\mid x\), the corresponding
pair is
\[
(d,x/d),
\]
and this pair is admissible exactly when
\[
\max(d,x/d)\le n.
\]
Hence the smallest such \(n\) is obtained by minimising
\[
\max(d,x/d)
\]
over all divisors \(d\) of \(x\).\qedhere
\end{proof}

\noindent
Thus the first appearance of \(x\) is determined by its most balanced factor
pair.
\ChangeStart
More precisely, if
\[
d_-(x):=\max\{d:d\mid x,\ d\le\sqrt{x}\},
\]
then
\[
n_0(x)=\frac{x}{d_-(x)}
=\min\{d:d\mid x,\ d\ge\sqrt{x}\}.\ChangeEnd
\]

\clearpage
\begin{remark}
For a prime \(p\), the only unordered factorization is \(1\cdot p\). Hence
\[
n_0(p)=p.
\]

\noindent
For a square \(m^2\), the diagonal pair \((m,m)\) gives
\[
n_0(m^2)\le m.
\]
Conversely, every factorization
\[
m^2=ab
\]
satisfies
\[
\max(a,b)\ge\sqrt{ab}=m.
\]
Therefore
\[
n_0(m^2)=m.
\]
\end{remark}

\begin{proposition}
For every \(x\ge1\),
\[
N(x)=\{n\ge n_0(x)\}.
\]
\end{proposition}

\begin{proof}
If \((a,b)\in P_x(n)\), then \(a,b\le n\). For every \(m\ge n\), one still
has \(a,b\le m\), so
\[
(a,b)\in P_x(m).
\]
Thus once \(x\) appears, it never disappears. Therefore its support schedule is
the tail beginning at the first appearance.
\end{proof}

\section{Pair admission and filtration}

The ordered factor family grows monotonically with \(n\).

\begin{definition}
For an ordered factor pair \((a,b)\) with \(ab=x\), define its admission time by
\[
t_x(a,b):=\max(a,b).
\]
\end{definition}

\begin{proposition}
For every ordered factor pair \((a,b)\) with \(ab=x\), and every \(n\ge1\),
\[
(a,b)\in P_x(n)
\quad\Longleftrightarrow\quad
t_x(a,b)\le n.
\]
\end{proposition}

\begin{proof}
By definition,
\[
(a,b)\in P_x(n)
\]
if and only if
\[
1\le a,b\le n
\qquad\text{and}\qquad
ab=x.
\]
For a fixed factor pair of \(x\), this is equivalent to
\[
\max(a,b)\le n,
\]
that is,
\[
t_x(a,b)\le n.
\]
\end{proof}

\noindent
\ChangeStart
Equivalently, choosing the first factor as a divisor gives the exact window
\[
P_x(n)
\longleftrightarrow
\left\{d:d\mid x,\ \left\lceil\frac{x}{n}\right\rceil\le d\le n\right\},
\qquad
(a,b)\longmapsto a,
\]
and therefore
\[
\#P_x(n)
=
\#\left\{d:d\mid x,\ \left\lceil\frac{x}{n}\right\rceil\le d\le n\right\}.
\]
Indeed, for a divisor \(d\mid x\), the complementary factor \(x/d\) is at most
\(n\) exactly when \(d\ge\lceil x/n\rceil\).\ChangeEnd

\clearpage
\begin{proposition}
The family
\[
P_x\bigl(n_0(x)\bigr)
\subseteq
P_x\bigl(n_0(x)+1\bigr)
\subseteq
P_x\bigl(n_0(x)+2\bigr)
\subseteq\cdots
\]
is an increasing filtration.
\end{proposition}

\begin{proof}
If \((a,b)\in P_x(n)\), then \(a,b\le n\). Hence \(a,b\le n+1\), and so
\[
(a,b)\in P_x(n+1).
\]
Therefore
\[
P_x(n)\subseteq P_x(n+1)
\]
for every \(n\ge1\).
\end{proof}

\noindent
Thus a number may be read not only by its full set of factorizations, but by
the order in which its ordered factorizations become admissible.

\begin{remark}
Squares and nonsquares behave differently at first appearance. If \(x=m^2\),
then the unique most balanced pair is the diagonal pair \((m,m)\), and the
first admitted family consists of that pair alone.

\noindent
If the most balanced factor pair is off-diagonal, then the two ordered pairs
\[
(a,b)
\qquad\text{and}\qquad
(b,a)
\]
enter together.
\end{remark}

\section{Motion}

We now connect the pair filtration to the Euclidean coordinates of the number.

\noindent
For every level \(n\), the natural number \(x\) determines the unique
Euclidean coordinate
\[
(q_n,r_n)
=
\bigl(\lfloor x/n\rfloor,\ x\bmod n\bigr).
\]
This coordinate exists whether or not \(x\) occurs in the \(n\times n\)
multiplication table. Before first appearance, it is a Euclidean coordinate
without an admissible factor-pair witness in that table. Its occupancy begins
precisely at the first appearance:
\[
P_x(n)\neq\varnothing
\quad\Longleftrightarrow\quad
n\ge n_0(x).
\]

\begin{proposition}
Whenever \(P_x(n)\neq\varnothing\), all ordered pairs in \(P_x(n)\) project to
the same Euclidean cell \((q_n,r_n)\). The multiplicity contributed by the
number \(x\) to that cell is
\[
\#P_x(n).
\]
\end{proposition}

\begin{proof}
If \((a,b)\in P_x(n)\), then
\[
ab=x.
\]
The Euclidean coordinates of the product at level \(n\) are therefore
\[
\left(
\left\lfloor\frac{ab}{n}\right\rfloor,
ab\bmod n
\right)
=
\left(
\left\lfloor\frac{x}{n}\right\rfloor,
x\bmod n
\right)
=
(q_n,r_n),
\]
independently of the chosen pair \((a,b)\).
Each pair in \(P_x(n)\) contributes one occurrence of \(x\) to this same cell.
Hence the multiplicity carried there by \(x\) is
\[
\#P_x(n).
\]
\end{proof}

\noindent
Thus the ordered factor family does not spread across several cells at a fixed
level. Once the number appears, all of its admitted ordered factorizations
accumulate inside one Euclidean cell.

\noindent
The motion of the number therefore has two simultaneous aspects:
\begin{itemize}
\item the Euclidean motion of its coordinate
\[
n\longmapsto(q_n,r_n),
\]
which is defined at every level;
\item the internal growth of its admitted ordered factor family
\[
P_x(n),
\]
whose occupancy begins at \(n_0(x)\).
\end{itemize}

\begin{proposition}[One-step Euclidean motion]
Let
\[
x=q_n n+r_n,
\qquad
0\le r_n<n,
\]
and define the quotient correction
\[
\kappa_n
=
\left\lfloor
\frac{r_n-q_n}{n+1}
\right\rfloor.
\]
Then
\[
q_{n+1}=q_n+\kappa_n,
\qquad
r_{n+1}
=
r_n-q_n-\kappa_n(n+1).
\]
In particular,
\[
r_{n+1}\equiv r_n-q_n\pmod{n+1}.
\]
\end{proposition}

\begin{proof}
From
\[
x=q_n n+r_n
\]
we obtain
\[
x=q_n(n+1)+(r_n-q_n).
\]
Reducing \(r_n-q_n\) to its unique representative in the interval
\[
[0,n+1)
\]
requires subtracting
\[
\kappa_n(n+1),
\qquad
\kappa_n
=
\left\lfloor
\frac{r_n-q_n}{n+1}
\right\rfloor.
\]
Hence
\[
x
=
(q_n+\kappa_n)(n+1)
+
\bigl(r_n-q_n-\kappa_n(n+1)\bigr),
\]
which gives the stated formulas.
\end{proof}

\begin{remark}
At level \(n=x\), all ordered factor pairs of \(x\) have been admitted, and
\[
q_x=1,
\qquad
r_x=0.
\]
For every \(n>x\), one has
\[
q_n=0,
\qquad
r_n=x.
\]
Thus the factor family is complete at level \(x\), while the Euclidean
coordinate becomes permanently constant from level \(x+1\) onward.

\noindent
Every number eventually settles in the first quotient row.
\end{remark}

\section{Examples}

\noindent\textbf{Example 1: \(x=30\).}

The divisors of \(30\) are
\[
1,2,3,5,6,10,15,30.
\]
The most balanced factor pair is
\[
5\cdot6,
\]
hence
\[
n_0(30)=6.
\]

\noindent
The ordered factor families begin as
\[
P_{30}(6)
=
\{(5,6),(6,5)\},
\]
\[
P_{30}(10)
=
\{(3,10),(5,6),(6,5),(10,3)\},
\]
\[
P_{30}(15)
=
\{(2,15),(3,10),(5,6),(6,5),(10,3),(15,2)\},
\]
and
\[
P_{30}(30)
=
\{
(1,30),(2,15),(3,10),(5,6),
(6,5),(10,3),(15,2),(30,1)
\}.
\]

\noindent
At the same levels, the Euclidean coordinates are read from
\[
30=5\cdot6+0,
\qquad
30=3\cdot10+0,
\qquad
30=2\cdot15+0,
\qquad
30=1\cdot30+0.
\]
Thus the occupied cell moves through quotient levels while its internal
content grows in stages.

\medskip

\noindent\textbf{Example 2: \(x=31\).}

Since \(31\) is prime,
\[
n_0(31)=31,
\]
and
\[
P_{31}(31)
=
\{(1,31),(31,1)\}.
\]
No further factor pairs ever appear. Thus the prime case has late appearance
and minimal growth.

\medskip

\noindent\textbf{Example 3: \(x=36\).}

The most balanced factor pair is
\[
6\cdot6,
\]
so
\[
n_0(36)=6.
\]
At first appearance one has
\[
P_{36}(6)=\{(6,6)\},
\]
so the initial family is diagonal. Later the off-diagonal layers enter:
\[
(4,9),(9,4),
\qquad
(3,12),(12,3),
\]
\[
(2,18),(18,2),
\qquad
(1,36),(36,1).
\]
Thus the square begins from the diagonal and unfolds outward in symmetric
layers.

\section{Interpretation}

The first appearance records when the number first appears. The support
schedule records when its Euclidean coordinate becomes occupied. The pair
filtration records how its ordered factorizations are progressively admitted.
The Euclidean trajectory records where the number sits in quotient--remainder
coordinates at each level.

This is the dual, in spirit, of Euclidean decomposition. There, one fixes a
base and studies all products. Here, one fixes a number and studies its path
across growing bases.

In this sense, we may read a number not only as a static integer, but as
natural motion:
\[
x
\rightsquigarrow
\bigl(
n_0(x),\
N(x),\
P_x(n),\
(q_n,r_n)
\bigr).
\]

\par\vspace*{0.6em}
\noindent
This motion belongs to the multiplication table itself.

\clearpage
\setcounter{page}{1}
\setcounter{proposition}{6}
\setcounter{definition}{5}
\let\remark\EDMTsupplementremark
\let\endremark\endEDMTsupplementremark

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 16 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22780091}{10.5281/zenodo.22780091}.\\
  31 octobre 2026. \textit{Suppl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[First appearance is a remainder-zero hitting time]
\SupplementStartMark{}Let
\[
a(x)=d_-(x),
\qquad
b(x)=n_0(x)=\frac{x}{a(x)}.
\]
Then
\[
(q_{b(x)},r_{b(x)})=(a(x),0).
\]
Equivalently, the first occupied Euclidean cell always lies on the remainder-zero seam.
\end{proposition}

\begin{proof}
By the first-appearance formula, the most balanced factor pair is
\[
x=a(x)b(x),
\qquad
b(x)=n_0(x).
\]
Division of \(x\) by the base \(b(x)\) therefore gives
\[
x=a(x)b(x)+0.
\]
Hence \(q_{b(x)}=a(x)\) and \(r_{b(x)}=0\).
\end{proof}

\begin{corollary}[Prime test at first appearance]
For every \(x\ge1\),
\[
\lceil\sqrt{x}\rceil\le n_0(x)\le x,
\]
and
\[
n_0(x)=x
\qquad\Longleftrightarrow\qquad
x=1\ \text{or}\ x\ \text{is prime}.
\]
\end{corollary}

\begin{proof}
Any occupied level satisfies \(x=ab\le n^2\), giving the lower bound, while the pair \((1,x)\) gives the upper bound. If \(x>1\) is composite, a nontrivial factorization has both factors strictly below \(x\), so \(n_0(x)<x\). If \(x\) is prime, only \((1,x)\) and its transpose are available, so \(n_0(x)=x\). The case \(x=1\) is immediate.
\end{proof}

\section*{Exact admission arithmetic}

Set
\[
M_x(n):=\#P_x(n)\qquad(n\ge1),
\qquad
M_x(0):=0,
\qquad
\Delta_x(n):=M_x(n)-M_x(n-1).
\]

\begin{theorem}[Exact admission increment]
For every \(x,n\ge1\),
\[
\Delta_x(n)
=
2\mathbf 1_{\{n\mid x,\ n^2>x\}}
+
\mathbf 1_{\{n^2=x\}}.
\]
Thus every admission increment is \(0\), \(1\), or \(2\).
\end{theorem}

\begin{proof}
Passing from level \(n-1\) to level \(n\) adds only the boundary positions
\[
(n,j),\ (j,n),
\qquad 1\le j<n,
\]
and the corner \((n,n)\). If \(x=nj\) with \(j<n\), the two distinct transposed witnesses enter, giving increment \(2\). This occurs exactly when \(n\mid x\) and \(n^2>x\). If \(x=n^2\), only the diagonal corner enters, giving increment \(1\). No other new witness is possible.
\end{proof}

\begin{corollary}[Admission--seam synchronization]
For every \(n\ge n_0(x)\),
\[
\Delta_x(n)>0
\qquad\Longleftrightarrow\qquad
r_n=0.
\]
Before first appearance, the implication need not hold.
\end{corollary}

\begin{proof}
For \(n\ge n_0(x)\), one has \(x\le n^2\). The admission theorem then says \(\Delta_x(n)>0\) exactly when \(n\mid x\). Euclidean remainder satisfies \(r_n=0\) exactly when \(n\mid x\). Before first appearance a divisor can occur while its complementary factor is still outside the table.
\end{proof}

\begin{proposition}[Admission-time spectrum]
The distinct levels at which new ordered factor pairs enter are exactly
\[
T(x)=\{d:d\mid x,\ d\ge\sqrt{x}\}.
\]
Consequently,
\[
\#T(x)=\left\lceil\frac{\tau(x)}{2}\right\rceil,
\]
where \(\tau(x)\) is the number of positive divisors of \(x\).
\end{proposition}

\begin{proof}
An ordered factor pair \((a,b)\) enters at \(\max(a,b)\), which is a divisor of \(x\) not below \(\sqrt{x}\). Conversely, if \(d\mid x\) and \(d\ge\sqrt{x}\), then \((x/d,d)\) has admission time \(d\). Divisors pair under \(d\leftrightarrow x/d\); exactly half lie above the square root, with the square root itself unpaired when \(x\) is a square.
\end{proof}

\begin{corollary}[Exact multiplicity growth and parity]
For every \(n\ge1\),
\[
M_x(n)
=
2\#\{d:d\mid x,\ \sqrt{x}<d\le n\}
+
\mathbf 1_{\{x\text{ is a square and }\sqrt{x}\le n\}}.
\]
Hence
\[
M_x(n)\ \text{is odd}
\qquad\Longleftrightarrow\qquad
x=a^2\ \text{for some }a\le n.
\]
Moreover, for \(n\ge\lceil\sqrt{x}\rceil\),
\[
M_x(n)
=
\tau(x)-2\#\{d:d\mid x,\ d>n\}.
\]
\end{corollary}

\begin{proof}
Each divisor strictly above \(\sqrt{x}\) corresponds to one off-diagonal unordered factor pair and therefore to two ordered witnesses. In the square case the central divisor contributes the unique diagonal witness. For the final formula, when \(n^2\ge x\), a factorization fails to fit exactly when one factor exceeds \(n\); the two excluded divisor sets are complementary and disjoint, so they have the same cardinality.
\end{proof}

\section*{Post-appearance quotient motion}

\begin{theorem}[Nearest-row law after first appearance]
For every \(n\ge n_0(x)\),
\[
q_{n+1}\in\{q_n,q_n-1\}.
\]
Equivalently, in the one-step law
\[
q_{n+1}=q_n+\kappa_n,
\qquad
\kappa_n=
\left\lfloor\frac{r_n-q_n}{n+1}\right\rfloor,
\]
one has
\[
\kappa_n\in\{-1,0\}.
\]
\end{theorem}

\begin{proof}
Once \(n\ge n_0(x)\), the number is represented in the \(n\times n\) table, hence \(x\le n^2\) and therefore \(0\le q_n\le n\). Since \(0\le r_n<n\),
\[
-n\le r_n-q_n<n.
\]
Thus
\[
-1<\frac{r_n-q_n}{n+1}<1,
\]
so its floor is either \(-1\) or \(0\).
\end{proof}

\begin{corollary}[Uninterrupted quotient staircase]
Let
\[
a(x)=\frac{x}{n_0(x)}.
\]
The occupied trajectory visits every quotient level
\[
a(x),a(x)-1,\ldots,1,0,
\]
and hence exactly \(a(x)+1\) distinct quotient values.
\end{corollary}

\begin{proof}
At first appearance, the preceding proposition gives \(q_{n_0}=a(x)\). For every \(n>x\), one has \(q_n=0\). By the nearest-row law, the occupied quotient can remain fixed or decrease by exactly one at each step, so no intermediate integer level can be skipped.
\end{proof}

\section*{Quotient plateaux and exact quotient counts}

\begin{proposition}[Quotient plateaux]
For every integer \(q\ge1\),
\[
q_n=q
\qquad\Longleftrightarrow\qquad
\left\lfloor\frac{x}{q+1}\right\rfloor+1
\le n\le
\left\lfloor\frac{x}{q}\right\rfloor.
\]
For \(q=0\), one has \(q_n=0\) exactly when \(n>x\).
On each plateau with constant quotient \(q\),
\[
r_{n+1}=r_n-q
\]
for consecutive bases inside that plateau.
\end{proposition}

\begin{proof}
For \(q\ge1\),
\[
\left\lfloor\frac{x}{n}\right\rfloor=q
\quad\Longleftrightarrow\quad
q\le\frac{x}{n}<q+1
\quad\Longleftrightarrow\quad
\frac{x}{q+1}<n\le\frac{x}{q}.
\]
Taking integer bounds gives the interval. If the quotient remains \(q\), then
\[
r_n=x-qn,
\]
so increasing \(n\) by one decreases the remainder by \(q\).
\end{proof}

\begin{theorem}[Exact number of distinct Euclidean quotients]
Let
\[
s=\lfloor\sqrt{x}\rfloor,
\qquad
t=\left\lfloor\frac{x}{s+1}\right\rfloor.
\]
Then
\[
\#\left\{\left\lfloor\frac{x}{n}\right\rfloor:n\ge1\right\}
=s+t+1.
\]
Equivalently, the count is \(2s\) if \(x<s(s+1)\), and \(2s+1\) if \(x\ge s(s+1)\).
\end{theorem}

\begin{proof}
For \(1\le n\le s\), the values \(\lfloor x/n\rfloor\) are strictly decreasing. For \(n\ge s+1\), all quotient values lie in \(\{0,1,\ldots,t\}\). Conversely, every \(1\le j\le t\) occurs: put \(n=\lfloor x/j\rfloor\). Then \(n\ge s+1\), and writing \(x=jn+\rho\) with \(0\le\rho<j\le s<n\) gives \(\lfloor x/n\rfloor=j\). Quotient zero occurs for \(n>x\). The two sets of values are disjoint, giving \(s+t+1\). Since \(s^2\le x<(s+1)^2\), one has \(t\in\{s-1,s\}\), with \(t=s\) exactly when \(x\ge s(s+1)\).
\end{proof}

\begin{corollary}[Preappearance and occupied quotient counts]
Let
\[
a=a(x)=\frac{x}{n_0(x)},
\qquad
b=n_0(x).
\]
The occupied trajectory has exactly \(a+1\) distinct quotient values. The preappearance trajectory \(1\le n<b\) has exactly
\[
s+t-a+\mathbf 1_{\{b\ge a+2\}}
\]
distinct quotient values.
\end{corollary}

\begin{proof}
For \(x=1\), the preappearance set is empty and the formula gives zero. Assume henceforth that \(x\ge2\), so that \(b\ge2\).

The occupied count is the staircase corollary. The complete trajectory has \(s+t+1\) distinct quotients. For \(n<b\),
\[
q_n\ge\left\lfloor\frac{ab}{b-1}\right\rfloor
=a+\left\lfloor\frac{a}{b-1}\right\rfloor,
\]
so a preappearance quotient can overlap the occupied set \(\{0,1,\ldots,a\}\) only at \(a\). This overlap occurs exactly when \(b\ge a+2\). Subtract the \(a+1\) occupied values from the total and restore the one common value when it occurs.
\end{proof}

\section*{Completion and cumulative occupancy}

\begin{proposition}[Exact completion time]
The full ordered factor family is attained for the first time at level \(x\):
\[
P_x(n)=\{(d,x/d):d\mid x\}
\qquad\Longleftrightarrow\qquad
n\ge x.
\]
Consequently,
\[
M_x(n)=\tau(x)
\qquad(n\ge x).
\]
\end{proposition}

\begin{proof}
If \(n\ge x\), every divisor \(d\mid x\) and its complement \(x/d\) are at most \(x\le n\), so the full family is admitted. Conversely, the full family contains \((1,x)\); this witness is absent whenever \(n<x\).
\end{proof}

\begin{theorem}[Exact integrated occupancy]
For every positive integer \(x\),
\[
\sum_{n=1}^{x}M_x(n)
=
(x+1)\tau(x)
-
\sum_{d\mid x}\max\left(d,\frac{x}{d}\right).
\]
\end{theorem}

\begin{proof}
The ordered witness \((d,x/d)\) first appears at
\[
t_d=\max\left(d,\frac{x}{d}\right)
\]
and is then present at every level \(n=t_d,t_d+1,\ldots,x\). Hence it contributes exactly
\[
x-t_d+1
\]
to the cumulative sum. Summing over all positive divisors \(d\mid x\) gives
\[
\sum_{d\mid x}\left(x+1-\max\left(d,\frac{x}{d}\right)\right),
\]
which is the stated identity.
\end{proof}

\begin{remark}
For the manuscript example \(x=30\), the unordered factor pairs have larger factors \(6,10,15,30\), so
\[
\sum_{n=1}^{30}M_{30}(n)
=31\cdot8-2(6+10+15+30)=126.
\]
\SupplementEndMark{}\end{remark}


\clearpage
\section*{Bibliographical note}
\noindent\textit{20 December 2026.}

The preceding canonical paper and the \emph{Suppl\'ement au canon} retain
their respective texts and statement numbering. The following connections
are recorded separately.

\subsection*{From table to number}

The array, its divisor description and its support are recorded in
\cite{opening,window,support}. The transport of the array and its
rank-independent coordinate law are developed in \cite{update,transport}.
Here the same coordinates are read with the number fixed and the base
varying. In particular, the positive-indexed family \(P_x(n)\) distinguishes
the existence of the Euclidean address from the admission of witnesses
to that address.

The balanced divisor pair in the canonical paper is the pair of central
divisors
\[
 a(x)=\operatorname{A033676}(x),\qquad
 b(x)=n_0(x)=\operatorname{A033677}(x)
\]
\cite{a033676,a033677}. The support schedule gives the exact counting
identity
\[
 \#\{x\ge1:b(x)\le n\}=\operatorname{A027424}(n).
\]
This is the classical distinct-product count in the positive-indexed
multiplication table \cite{a027424}, where the same relation with the upper
central divisor is recorded. Its asymptotic order is determined in
Ford's work on divisors in intervals \cite{ford2008}. The number of
first appearances at level \(n\) is correspondingly A062854~\cite{a062854},
using zero for the distinct-product count at level zero.

\subsection*{Admission times and cumulative occupancy}

In the supplement's notation the admission-time spectrum \(T(x)\),
listed in increasing order, is row \(x\) of A161908~\cite{a161908}.
It has length A038548~\cite{a038548}, and the complete ordered family
has cardinality \(\tau(x)=\operatorname{A000005}(x)\)~\cite{a000005}.
The upper-divisor sum
\[
 U(x)=\sum_{\substack{d\mid x\\ d\ge\sqrt{x}}} d
     =\operatorname{A070038}(x)
\]
\cite{a070038}
counts each admission time once, whereas the integrated occupancy
weights each off-diagonal admission twice. With \(s=\lfloor\sqrt{x}\rfloor\),
the supplement's integrated occupancy consequently reads
\[
 \sum_{n=1}^{x} M_x(n)
 =(x+1)\tau(x)-2U(x)+s\mathbf 1_{\{s^2=x\}}.
\]
The last term corrects the weight of the diagonal witness.

\clearpage
\subsection*{Floor quotients and occupied motion}

The positive quotient spectrum of the complete trajectory is the set
\[
 \mathcal Q(x)=\{\lfloor x/n\rfloor:1\le n\le x\}.
\]
Lagarias and Richman study precisely these sets as initial intervals
of the floor quotient partial order on the positive integers
\cite[Proposition 2.3]{lagarias2024}. In the supplement's notation,
\(s=\lfloor\sqrt{x}\rfloor\) and \(t=\lfloor x/(s+1)\rfloor\), their
description of the positive spectrum gives
\[
 \#\mathcal Q(x)=s+t=\operatorname{A055086}(x)
 \quad\text{and}\quad
 \#(\mathcal Q(x)\cup\{0\})=s+t+1=\lfloor\sqrt{4x+1}\rfloor
\]
\cite{a055086}. Their subsequent work interpolates between floor quotient
and divisor orders \cite{lagariasafloor}. These orders concern quotient
values; the present trajectory separately records the base, remainder
and admission of factor-pair witnesses.

After first appearance the occupied positive quotient spectrum is
\(\{1,\ldots,a(x)\}\). For each such quotient \(q\), the last base on its
occupied plateau is
\[
 e_q=\left\lfloor\frac{x}{q}\right\rfloor .
\]
Indeed the plateau bounds in the supplement give the endpoint, and the
staircase law ensures that it is attained after first appearance.
At the endpoint,
\[
 r_{e_q}=x-qe_q=x\bmod q,
 \qquad q_{e_q+1}=q-1.
\]
The second equality follows because the plateau ends there and the
occupied quotient cannot skip any row.

Consequently the endpoint is an admission time exactly when \(q\mid x\):
if \(q\mid x\), the remainder is zero and the admission--seam
synchronization applies; if \(q\nmid x\), no new witnesses enter there.
No admission occurs in the interior of a positive plateau, since an exact
division \(x=qn\) has \(n=e_q\).

Thus the \(a(x)\) occupied downward quotient steps split into
\[
 \begin{aligned}
 \#\{\text{steps at an admission}\}
     &=\left\lceil\frac{\tau(x)}2\right\rceil,\\
 \#\{\text{steps without an admission}\}
     &=a(x)-\left\lceil\frac{\tau(x)}2\right\rceil.
 \end{aligned}
\]
Here a step is counted at its departure base \(e_q\).
The first appearance and the subsequent admissions are therefore
distinguished among the quotient-plateau endpoints by exact divisibility.
The identities are consequences of the supplement's admission and
quotient laws, rather than claims of novelty for the classical quotient
or divisor sets.

\clearpage
\begin{landscape}
\thispagestyle{empty}
\vspace*{\fill}
\begin{center}
\includegraphics[width=\linewidth,height=.88\textheight,keepaspectratio]{06_Plot_03_A395409_Conception_N100000.png}

\medskip
\small Original companion plot to \emph{On the Motion of Numbers}.
\href{https://oeis.org/A395409}{OEIS A395409}, \(1\le n\le100000\).
\end{center}
\vspace*{\fill}
\end{landscape}
\end{document}